\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\hypersetup{pdftitle={A three-tail comparison for Bernoulli sums with six equal exceptional weights},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\file}[1]{\nolinkurl{#1}}
\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont A three-tail comparison for Bernoulli sums with six equal exceptional weights\par}
\vspace{10pt}
{\large Robert Barritz\par}
\vspace{4pt}
{\small\bfseries Prepared with substantive AI assistance\par}
\vspace{7pt}
{\small Preprint \textperiodcentered\ Version 1 \textperiodcentered\ 2 November 2026\par}
\end{center}

\begin{abstract}
Let $U\sim\Bin(6,p)$ and $V\sim\Bin(n,p)$ be independent, where
$n\ge1$, $a,b\ge0$ and $6a+nb=1$. We give a candidate proof that
$\Pp[aU+bV>p]\ge p$ for $0<p<1/3$, and that the non-strict event
has probability at least $p$ for $0\le p\le1/3$, with both weight
orders included. The specialized step compares three conditional tails:
retaining the central-tail excess reduces a Gaussian lower bound to an
affine function of one tail. Elementary coefficient bounds exceed the
explicit approximation error for $n\ge200$. Capacity minimization,
small-ratio estimates and two complete exact calculations over
1,388,365 residual endpoints finish the argument. The smaller class
cases use the earlier one- through five-exceptional candidate results.
Central-tail retention, normal comparison and capacity propagation are
inherited methods; the contribution is their specific six-exceptional
comparison and the resulting complete restricted family.
\end{abstract}

\noindent\textbf{Assurance status.}
The theorem and its analytic and inherited inputs are provisional
candidate results. A complete written argument, participating AI
examinations and two separately written exact calculations, each covering
all 1,388,365 retained endpoints, support the claim. These calculations
check the finite probabilities, not the general reductions or cited
proofs. No qualified human mathematical examination or formal proof of
this work is recorded. Complete mechanical checking or qualified human
critical examination of the remaining load-bearing analytic and inherited
arguments, or a documented combination, is still missing before the
candidate result can be treated as established.

\section{The result and the three-tail mechanism}

For normalized nonnegative weights, Milojevi\'c and Sudakov~\cite{ms}
conjecture that the probability a weighted Bernoulli sum is at least its
mean is at least its common success probability $p$, for $0\le p\le1/3$.
Here six coordinates have one weight and the remaining coordinates have
another. Calling the first class exceptional imposes no ordering on the
two values.

\begin{theorem}\label{thm:main}
Let $n\ge1$ be an integer and $a,b\ge0$ satisfy $6a+nb=1$.
For independent $U\sim\Bin(6,p)$ and $V\sim\Bin(n,p)$,
\[
 \Pp[aU+bV>p]\ge p\quad(0<p<1/3),\qquad
 \Pp[aU+bV\ge p]\ge p\quad(0\le p\le1/3).
\]
\end{theorem}

The strictness belongs to the event; its comparison with $p$ is weak.
For unequal positive weights with $n\le5$, exchanging the two classes
reduces this statement to the earlier candidates~\cite{k1,k2,k3,k4,k5}.
For an input stated with a weak event, fix the weights and let
$p\prime\downarrow p$ from above. Finite support gives
$\{\sum_jc_j B_j\ge p\prime\}=\{\sum_jc_j B_j>p\}$
for all sufficiently close $p\prime>p$; polynomial continuity of the
probability in the bias transfers the weak bound to the strict one.
The additional shapes therefore have both positive multiplicities at
least six, beginning at twelve coordinates and extending to unbounded
finite support. No arbitrary-multiplicity theorem or uniform positive
surplus for original weights is asserted.

The shared reduction minimizes the largest weight of an original losing
subset. Its minimum is called the capacity. Symmetry leaves one weight
ratio $d$, and active constraints reduce the problem to
\[
 p=\frac{R}{n+6d},\qquad
 H=\Pp[X+dY>R],\qquad
 X\sim\Bin(n,p),\quad Y\sim\Bin(6,p).
\]
Here $X,Y$ are independent, and $d$ belongs to the minimizing vector;
it need not equal the original ratio $a/b$. Write
$T_i=\Pp[X>\lfloor R-id\rfloor]$, $q=1-p$ and $z=pq$.
Write $\Phi$ for the standard normal distribution function and $\phi=\Phi'$ for its density.
For $d\ge1$, complementary reflection gives $T_i+T_{6-i}\ge1$
and $T_3\ge1/2$. Conditioning then gives
\begin{align}\label{eq:paired-intro}
 H-p\ge{}&(q^6-p^6)T_0
 +z(q-p)\{6(1-2z)T_1+15zT_2-(1+3z)\}\notag\\
 &+20z^3(T_3-\tfrac12).
\end{align}
The last term matters. In the upper bias chamber, replace the three
tails by their Gaussian approximations and compare their shifts with
the same tail $\tau=1-\Phi((6p-1)d/\sqrt{nz})$. The resulting expression
is at least $K+L\tau$, with $K\ge105/2048$ and $L>0$
in this upper chamber $1/4\le p<1/3$.
Section~\ref{sec:affine} proves this elementary comparison and accounts
for its error. It closes an unbounded regime without optimizing a normal
CDF numerically.

\paragraph{Relation to the preceding cases.}
The four-exceptional paper~\cite{k4} already retains an even central
tail above $1/2$; the five-exceptional paper~\cite{k5} already uses
weighted Gaussian comparison and a centered conditional-normal mixture.
Both use capacity propagation and exact finite closure. Those are
shared methods. At six exceptions the first Gaussian shift is $6p-1$
and the second is $2-6p$, whose ratio degenerates as $p$ approaches
$1/3$. The additional central shift $3-6p$ dominates the first, making
the affine comparison below possible. This particular three-tail
comparison, together with complete six-exceptional coverage, is the
modest incremental contribution. The purpose of this companion note
is to isolate that comparison and make its complete endpoint check
replayable. It does not supply a method for arbitrary exceptional
multiplicity. Consolidating the shared reduction and earlier cases
would give a more unified account; the present note is a restricted
extension of that series.

\paragraph{Prior-art scope.}
The inspected parent version~\cite{ms} retains the unrestricted
conjectural context. First Proof is a collection of mathematical
problems and submitted AI solutions; its second-batch Problem~3,
Submission~A~\cite{firstproof}, supplies
losing-family precursors and isolated-bias results, rather than the
full interval here. The published Fokkink--Meester--Pelekis
Proposition~4.5~\cite{fmp} gives the reciprocal-bias input below after
complementation; its separated-threshold Theorem~4.4 does not directly
give this mean-diagonal statement. The bounded source assessment found
no exact predecessor or demonstrated direct full-domain implication.
Both aiXiv services were explicitly searched, but their public-search
coverage was partial. The original Perrin--Redside article~\cite{perrin}
remains unread, leaving possible overlap with the classical reflection
ingredient unresolved. Source-version and correction-history limits are
recorded in the support. No first-result or worldwide-priority claim
follows from these searches.

\section{Capacity and complete endpoint coverage}\label{sec:capacity}

We use the inherited equal-binomial candidate input
\begin{equation}\label{eq:equal}
 \Pp[\Bin(N,p)>Np]\ge p\qquad(N\ge1,\ 0<p<1/3).
\end{equation}
A local classical-estimate and exact-finite proof is in
\cite[Appendix A]{k4}; it includes 234 exact critical-bias checks for
$N\le39$. Its candidate assurance is inherited here, rather than
promoted by the new finite calculation. The same finite-support limit
used at the end of this paper gives its non-strict closed endpoint.

The other special input applies to every finite normalized
nonnegative vector. In the published Proposition~4.5 of~\cite{fmp},
set its parameter $k=4$, so that the source bias and threshold are
$5/6$. Its upper bound is
$\Pp[\sum_j c_j B_j\ge5/6]\le5/6$. Complementing every bit gives
\begin{equation}\label{eq:sixth}
 \Pp[\textstyle\sum_jc_j B_j>1/6]\ge1/6,
 \quad B_j\sim\mathrm{Bernoulli}(1/6),\quad c_j\ge0,\quad\sum_jc_j=1.
\end{equation}
The strict event and the published $k>1$ scope are important here.

\begin{lemma}[Propagation]\label{lem:propagation}
If $A$ is an increasing event on finitely many bits,
$h(u)=\Pp_u(A)$ and $h(t)\ge t$ for some $0<t\le u<1$,
then $h(u)\ge u$.
\end{lemma}
\begin{proof}
Variance tensorization and the pivotal-bit derivative formula give
$h(1-h)\le u(1-u)h'$. For a nonconstant event, divide to see that
$\log(h/(1-h))-\log(u/(1-u))$ is nondecreasing. Its value at $t$
is nonnegative. Constant events satisfy the assertion directly.
\end{proof}

Fix $n\ge6$, an original bias $\alpha\in(0,1/3)$ and positive original
weights. If a coordinate exceeds $\alpha$, its success proves the
desired strict-event bound. Otherwise let $D$ be the subsets of original
weight at most $\alpha$; it contains every singleton. Define its capacity
as the minimum, over all normalized nonnegative weight vectors $c$, of
$\max_{S\in D}\sum_{j\in S}c_j$. This definition precedes the
one-dimensional encoding: if $r_i$ is the greatest ordinary count in
row $i$ of $D$, omitting absent rows, symmetry and convexity give
\begin{equation}\label{eq:F}
 t=\min_{0\le\rho\le\infty}F(\rho),\qquad
 F(\rho)=\max_{i:r_i\ge0}\frac{i\rho+r_i}{n+6\rho}.
\end{equation}
Indeed, average a minimizing vector over permutations in each class.
The minimum exists: writing $\lambda=6\rho/(n+6\rho)$
turns each row into $i\lambda/6+(r_i/n)(1-\lambda)$, so their
maximum is continuous on the compact interval $0\le\lambda\le1$.
The original vector is feasible, while singleton inclusion gives
$1/(n+6)\le t\le\alpha<1/3$.

\begin{lemma}[Capacity endpoints]\label{lem:capacity}
Apart from the faces in~\eqref{eq:equal} and the flat value $t=1/6$
covered by~\eqref{eq:sixth}, it suffices to prove $H\ge p$ at
\begin{gather}
 n\ge6,\quad d=A/B>0,\quad (A,B)=1,\quad d\le n,\notag\\
 \max(1,d)\le R\le2n,\quad\label{eq:domain}
 p=R/(n+6d)\in(0,1/3)\setminus\{1/6\}.
\end{gather}
There are two phases: $R=r$, $1\le r\le n$, $B\le6$; or
$R=r+d$, $1\le r\le n$, $B\le5$, $p>1/6$ and $R\ge2d$.
At a non-flat endpoint, full threshold rows active at $R$ have
slopes of both signs.
\end{lemma}
\begin{proof}
The minimizing faces leave $n$ or six equal positive weights, so
\eqref{eq:equal} applies. At any finite minimum of value $1/6$, use
\eqref{eq:sixth}. At an active row of a finite positive minimum $d$,
the derivative of its fraction in~\eqref{eq:F} is
$(i-6t)/(n+6d)$. Since $0<6t<2$, an active derivative can vanish only when
$t=1/6$. At a breakpoint the left and right derivatives of the
maximum are respectively the minimum and maximum of the active-row
derivatives. If they all had one sign, a small movement would lower
the maximum, preserving the inactive gaps. Thus opposite signs occur.
No uniqueness is needed: each face or flat minimum uses the stated
inputs, and every finite positive minimum with $t\ne1/6$ has these signs. A decreasing
row has index $k=0$ or $1$, and an increasing row has index $j>k$.
Their intersection gives
\[
 d=\frac{r_k-r_j}{j-k},\qquad R=kd+r_k,\qquad t=\frac R{n+6d}.
\]
This gives $B\le6$, or $B\le5$ if $k=1$. For $k=0$, singleton
inclusion gives $1\le R=r_0\le n$ and $d\le R$. For $k=1$,
$R=jd+r_j\ge2d$, hence $d\le r_1\le n$ and $R\le2n$.
The negative row-one derivative gives $p>1/6$ and $r_1>n/6\ge1$.
All bounds follow.

The full threshold losing family of the minimizing vector contains
$D$, so its strict winning family is contained in $D^c$. A mean-tail
bound for that vector at $t$ therefore gives $\Pp_t(D^c)\ge t$.
Lemma~\ref{lem:propagation} transfers it to the original bias $\alpha$.
The same containment handles faces and the flat case. Enlarging the
losing family to its full threshold profile preserves the active rows
that supplied the opposite signs.
\end{proof}

The upper threshold bound is inclusive. For a genuine capacity example
take $d=n$, $R=2n$, $p=2/7$. The losing row maxima are
$(n,n,0,\text{absent},\ldots)$; all singletons lose, and
\[
 F(\rho)=\frac{\max\{\rho+n,2\rho\}}{n+6\rho}
\]
decreases up to $\rho=n$ and increases afterward. Thus $R<2n$ would
discard a true minimum. This example explains a coverage obligation;
it is not an extremal-probability claim.

\section{Reflection and the affine three-tail comparison}\label{sec:affine}

Throughout this section assume~\eqref{eq:domain} and $d\ge1$.
Write $f_j=\Pp[X=j]$. The classical reflected-mass comparison used
in~\cite{k4,k5} is
\begin{equation}\label{eq:reflection}
 f_j/f_\ell\ge
 \left(\frac{p(n+1-c)}{qc}\right)^{j-\ell},\qquad
 c=(\ell+j+1)/2\le(n+1)/2,
 \quad0\le\ell<j\le n.
\end{equation}
To verify it, put $N=n+1$ and pair factors $(N-h)/h$ in the
binomial-mass ratio about $c$. Each paired product is
$((N-c)^2-\eta^2)/(c^2-\eta^2)\ge(N-c)^2/c^2$; a central factor, if
present, is $(N-c)/c$. In particular $f_j\ge f_\ell$ when
$c\le p(n+1)$.

Write $\kappa_i=\lfloor R-id\rfloor$. For $i=0,1,2$, pair
$\ell=\kappa_{6-i}-h$ with $j=\kappa_i+1+h$. The exact center is
$(\kappa_{6-i}+\kappa_i+2)/2\le R-3d+1$, with slack
\[
 p(n+1)-(R-3d+1)=6d(1/2-p)-q\ge2-5p>0.
\]
If the lower cut is negative its comparison is immediate. Otherwise
the largest partner obeys $\kappa_{6-i}+\kappa_i+1\le2R-6d+1<n$, since
$n>3R-6d$ and $R\ge1$. Thus~\eqref{eq:reflection} gives
$T_i+T_{6-i}\ge1$. Self-pairing at $i=3$ gives $T_3\ge1/2$
by the same bounds. Conditioning on $Y$ and collecting paired
coefficients now proves~\eqref{eq:paired-intro}. The positive
coefficients of $T_1,T_2,T_3$ are $\omega_1-\omega_5,\omega_2-\omega_4,\omega_3$, where
$\omega_i=\binom6i p^iq^{6-i}$; their sum is at most one.

We use two precisely scoped classical estimates. Doerr's
Theorem~10 in arXiv v4~\cite{doerr} gives
\begin{equation}\label{eq:doerr}
 \Pp[X>np]\ge1/4\qquad(np\ge\ln(4/3),\quad0<p<1).
\end{equation}
Schulz's dissertation Theorem~1~\cite{schulz}, for every real $s$, gives
\begin{equation}\label{eq:normal}
 \left|\Pp[X\le s]-\Phi((s-np)/\sqrt{npq})\right|
 <\delta:=\frac{41}{100}\frac{p^2+q^2}{\sqrt{npq}}.
\end{equation}
The source constant is $(\sqrt{10}+3)/(6\sqrt{2\pi})<41/100$.
Since $X>\lfloor s\rfloor$ is exactly $X>s$, evaluating the Gaussian
at the real cut introduces no additional floor penalty.

\begin{lemma}[Low bias]\label{lem:low}
For every $n\ge6$ and $d\ge1$ in~\eqref{eq:domain}, $p\le1/6$
implies $H>p$.
\end{lemma}
\begin{proof}
The endpoint bounds give
$R(n+6)-(n+6d)=n(R-1)+6(R-d)\ge0$, hence $p\ge1/(n+6)$.
The $T_1$ cut is $np+(6p-1)d\le np$, and
$np\ge n/(n+6)\ge1/2>\ln(4/3)$, so $T_1\ge1/4$.
For self-reflection at $T_2$, the center is at most $R-2d+1$
with slack $(2-6p)d-q\ge1-5p\ge p>0$.
If $\kappa_2<0$ then $T_2=1$. Otherwise the support condition is
$2\kappa_2+1\le2R-4d+1<n$: indeed $p\le1/6$ gives
$n\ge6R-6d$, and $4R-2d-1\ge2d-1>0$ because $R\ge d\ge1$.
Thus $T_2\ge1/2$. Substitution in~\eqref{eq:paired-intro} gives
$H-p\ge z(q-p)(1/2+3z/2)>0$.
\end{proof}

\begin{lemma}[Three-tail comparison]\label{lem:affine}
For $n\ge200$, $d\ge1$ and $1/6\le p<1/3$ in~\eqref{eq:domain},
$H>p$.
\end{lemma}
\begin{proof}
Put $x=d/\sqrt{nz}$, $u=6p-1$, $v=2-6p$, $w=3-6p$ and
$\tau=1-\Phi(ux)\in[0,1/2]$. By~\eqref{eq:normal}, the Gaussian
replacement of the last two terms of~\eqref{eq:paired-intro} is
\begin{align*}
 E={}&z(q-p)\{6(1-2z)\tau+15z\Phi(vx)-(1+3z)\}\\
 &+20z^3(\Phi(wx)-1/2),
 \qquad H-p\ge E-\delta.
\end{align*}
The last error bound uses the coefficient sum at most one, and drops
the nonnegative $T_0$ term.

First let $1/6\le p\le1/4$. Then $0\le u\le v,w$, so
$\Phi(vx)\ge1-\tau$ and $\Phi(wx)-1/2\ge1/2-\tau$. Hence $E\ge K+L\tau$,
where
\begin{align*}
 K&=z\{(q-p)(12z-1)+10z^2\},\\
 L&=z\{(q-p)(6-27z)-20z^2\}.
\end{align*}
An affine function on $[0,1/2]$ is bounded below by the smaller
endpoint value. Since $5/36\le z\le3/16$ and
$1/2\le q-p\le2/3$,
\[
 K\ge\frac5{36}\left(\frac12\frac23+10(5/36)^2\right)
 =\frac{1705}{23328},\qquad
 K+\frac L2=z(q-p)(2-3z/2)\ge\frac{275}{2304}.
\]
Also $\delta\le533/(300\sqrt{1000})<533/9000$ at $n\ge200$.
Consequently
\[
 H-p>\frac{1705}{23328}-\frac{533}{9000}
       =\frac{40433}{2916000}>0.
\]

Now let $1/4\le p<1/3$. The second shift is nonnegative, so
$\Phi(vx)\ge1/2$, while $w\ge u$ still gives
$\Phi(wx)-1/2\ge1/2-\tau$. This is the three-tail crux: even when
the second shift tends to zero, the central tail dominates the first.
Again $E\ge K+L\tau$, now with
\begin{align*}
 K&=z\{(q-p)(9z/2-1)+10z^2\},\\
 L&=z\{6(q-p)(1-2z)-20z^2\}.
\end{align*}
Here $3/16\le z\le2/9$, $1/3\le q-p\le1/2$ and
$9z/2-1\le0$. Keeping this last sign in the lower bound gives
\[
 K\ge z(-1/2+9z/4+10z^2)\ge\frac{105}{2048},\qquad
 L\ge z\left(6\frac13\frac59-20(2/9)^2\right)
       =\frac{10z}{81}>0.
\]
The polynomial bracket is increasing and positive at $z=3/16$.
Thus $E\ge105/2048$ uniformly in $x$. Finally
$\delta\le41/(40\sqrt{3n})<41/960$, because $\sqrt{600}>24$.
It follows that $H-p>105/2048-41/960=263/30720>0$.
All numerical comparisons here are rational bounds, with explicit
error direction; no sampled normal probabilities are used.
\end{proof}

\section{Small ratios and the finite remainder}\label{sec:finite}

For $0<d<1$, use the conditional-normal mixture already employed
for five exceptions~\cite{k5}. Conditioning in~\eqref{eq:normal} gives
\[
 H\ge\E\Phi((Y-6p)d/\sqrt{npq})-\delta
 \ge\frac12-\frac{6d^2}{8n}-\delta.
\]
Indeed $|\Phi''|\le1/\sqrt{2\pi e}<1/4$, so
$\Phi(y)\ge1/2+\phi(0)y-y^2/8$; the random argument has mean zero
and variance $6d^2/n$. Centering removes its linear term.

\begin{lemma}[Small ratios]\label{lem:small}
For $n\ge100$, $0<d<1$ and~\eqref{eq:domain}, $H>p$.
\end{lemma}
\begin{proof}
The quadratic loss is less than $3/400$. If $p\ge1/6$, then
$\delta<533/6600$ and
$H>1/2-3/400-533/6600=1/3+69/880>p$.
If $p\le1/6$ and $\mu=np\ge4$, then $npq\ge10/3>81/25$,
so $\delta<41/180$ and
$H>1/2-3/400-41/180=1/6+353/3600\ge p$.

If $\mu<4$, then $p<4/n\le1/25$ and
$1\le R<4+24/n<5$. Put $k=\lfloor R\rfloor\in\{1,2,3,4\}$,
$j=k+1$ and $p_0=k/(n+6)$. The event $X=j$ wins for every $Y$.
We have $p\ge p_0$ and $np<R<j$, so the mass at $j$ is increasing
between $p_0$ and $p$. Expanding that mass gives
\[
 \Pp_p[X=j]\ge\frac{k^j}{j!}
 \left(\frac{n-4}{n+6}\right)^5(1-p_0)^n
 >\frac{128}{1215}\left(\frac{48}{53}\right)^5
 >\frac{64}{1215}>\frac1{25}>p.
\]
There are at most five falling-factorial factors, each at least
$(n-4)/(n+6)$. Also
$n\log(1-p_0)\ge-nk/(n+6-k)>-k$.
Using $e<3$, the minimum of $k^{k+1}/((k+1)!3^k)$ for the four
values of $k$ is $128/1215$. Finally $48/53>9/10$ and
$(9/10)^5>1/2$ justify the last rational bounds.
\end{proof}

The preceding lemmas cover every endpoint with $n\ge200$.
One additional exclusion reduces the finite work. If $d^2\ge10n$
and $d\ge1$, low bias is already covered by Lemma~\ref{lem:low}.
For a positive gap $h$, Cantelli gives
$\Pp[X>np-h]\ge h^2/(nz+h^2)$: its failure event is the weak
event $X\le np-h$, so no floor correction is required. For
$1/6\le p\le1/4$, this gives $T_2\ge45/49$ and
\[
 6(1-2z)T_1+15zT_2-(1+3z)\ge73/147>0.
\]
For $1/4\le p\le3/10$, it gives $T_2\ge9/14$ and the same
bracket is at least $55/224>0$. For $3/10\le p<1/3$,
Doerr gives $T_2\ge1/4$, and Cantelli gives $T_3\ge10/(10+z)$.
Therefore
\begin{align*}
 H-p&\ge z(q-p)(3z/4-1)+10z^3\frac{10-z}{10+z}\\
 &\ge-\frac{337}{4500}+\frac{9261}{100000}\frac{22}{23}
 =\frac{141739}{10350000}>0.
\end{align*}
The estimates use $21/100\le z\le2/9$, $q-p\le2/5$ and
$1-3z/4\le337/400$ in this last chamber. In the first two,
the gaps are at least $d/2$ and $d/5$, respectively.

\begin{proposition}[Complete finite remainder]\label{prop:finite}
The following retained set contains every endpoint not covered above:
\begin{gather*}
 6\le n<200,\quad d=A/B,\quad(A,B)=1,\quad
 1\le A\le nB,\quad A^2<10nB^2,\\
 R=r+\varepsilon d,\quad1\le r\le n,\quad
 \varepsilon\in\{0,1\},\quad
 1\le B\le6-\varepsilon,\\
 \max(1,d)\le R\le2n,\quad
 p=R/(n+6d)\in(0,1/3)\setminus\{1/6\}.
\end{gather*}
For $\varepsilon=1$ require $p>1/6$ and $R\ge2d$.
For the full profile $r_i=\min(n,\lfloor R-id\rfloor)$, omit
negative rows and require active rows $id+r_i=R$ with both signs
of $i-6p$. Exclude $d\ge1,p\le1/6$, and $d<1,n\ge100$.
Remove phase-one overlap when $B=1,R\le n$.
The retained set has 1,388,365 endpoints, and $H\ge p$ at every one.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:capacity} supplies both phases, all bounds and the
active-sign condition. Lemmas~\ref{lem:low}--\ref{lem:small} and the
Cantelli argument justify exactly the stated exclusions. Before any
filtering, the phase bounds give at most
$36\sum_{n=6}^{199}n^2=95,279,220$ tuples, so the enclosure is finite.
For reduced noninteger $d$ the phases are disjoint. For $B=1$, their
common integral thresholds occur exactly at $R\le n$ and are emitted
once. In particular the inclusive boundary $R=2n$ is retained whenever
it has not been disposed of analytically.

Here is the exact probability comparison executed on that set. Write
$R=\Lambda/B$ and reduce $p=P/Q=\Lambda/(nB+6A)$.
Set $W=Q-P$ and $D_n=Q^n$. Then
\[
 m_j=\binom njP^jW^{n-j},\qquad
 c_i=\left\lfloor\frac{\Lambda-iA}{B}\right\rfloor,\qquad
 S_i=\sum_{j>c_i}m_j.
\]
Use $S_i=D_n$ for $c_i<0$ and $S_i=0$ for $c_i\ge n$.
Then the numerator of $H$ over $Q^{n+6}$ is
\[
 J=\sum_{i=0}^6\binom6i P^iW^{6-i}S_i,
 \qquad H\ge p\ \Longleftrightarrow\ QJ-PQ^{n+6}\ge0.
\]
Thus the finite test is the original strict-event inequality, not the
stronger paired or Gaussian sufficient condition.

Two separately written implementations enumerate and test every
retained endpoint with exact integers. Both finish with zero failures;
all 194 support-size counts, input/output hashes and minimum comparisons
agree. The recurrence kernel starts at $m_0=W^n$, checks divisibility
in $m_{j+1}=m_j(n-j)P/((j+1)W)$ and verifies $\sum_jm_j=D_n$.
The other implementation provides a separate generator and probability
kernel from the shared specification. Canonical tuple order,
serialization, complete digests, per-$n$ certificates, semantic controls
and exact source identities are supplied with the verification report.
Agreement establishes the stated finite arithmetic scope; it does not
verify the preceding general reductions by itself.
\end{proof}

For an exact finite anchor, the least retained difference is
$18555454002492/302875106592253$, at $n=7$, $d=1$, $R=4$,
$p=4/13$. This is the equal-weight thirteen-coordinate case. It is
a check on this finite set, not a sharp bound for the full family.

\begin{proof}[Completion of Theorem~\ref{thm:main}]
For unequal positive weights with $n\le5$, exchange classes and use
the corresponding candidate in~\cite{k1,k2,k3,k4,k5}, with six
ordinary coordinates, using the finite-support strict-event conversion
after Theorem~\ref{thm:main} when needed. Equal values and zero-weight faces use
\eqref{eq:equal}. For $n\ge6$, capacity faces and the flat value
are covered in Section~\ref{sec:capacity}; positive non-flat minima
are covered by the analytic lemmas or Proposition~\ref{prop:finite}.
Containment and propagation prove the original strict comparison.

At $p=1/3$, approach from below with the original weights fixed.
Their support is finite, so eventually the strict event at bias
$\alpha<1/3$ is precisely the event of weight at least $1/3$.
The probability of that fixed family is a polynomial in $\alpha$.
Taking the limit proves the non-strict endpoint. The assertion at
zero is immediate. No strict-event conclusion at $p=1/3$ is needed.
\end{proof}

\section{Scope, further extensions, and assurance}

\paragraph{Scope and further directions.}
The result covers all finite $n$, both orders of the two weights,
equal and zero-weight faces, and the stated bias interval. Its new
positive unequal shapes have both multiplicities at least six.
The affine comparison uses the six-bit coefficients specifically;
it proves no arbitrary-multiplicity extension. A consolidation of
the shared capacity, reflection and inherited equal-binomial
dependencies would improve assurance across the series. No global
uniform surplus is asserted, and three equal positive weights already
preclude adding strict exceedance at $p=1/3$.

\paragraph{Research standard, status and verification.}
The author uses the \emph{AI Assisted Mathematical Research Public
Release Standard} (AIM-R), the author's own published research and
verification protocol, version 2.6, editorial edition 2~\cite{aimr}.
It is an author-adopted protocol, not external accreditation. The main
theorem, its analytic components and inherited inputs have candidate
status. Their evidence combines the written argument, participating
analytic and source examinations, rational coefficient checks and the
two complete exact finite passes. The matching Public Research
Assurance Record, \file{assurance.json}, and the Verification and
Reproducibility Report, \file{REPORT.md}, map claims to those routes,
their trust base and remaining work. The analytic and inherited
load-bearing arguments still lack the complete mechanical or qualified
human examination needed for established status. Statement and
application checks of Doerr, Schulz and the published reciprocal-bias
input do not constitute a new verification of those sources' proofs.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted with proof development, programming, source
assessment, participating examinations and exposition. During proof
development, examinations shared provider and project context, including proof,
specification or expected-count exposure as recorded in the report;
drafting is not an independent exposition audit. A separate fresh-context,
same-provider AI exposition audit reconstructed representative steps
from the paper and support. Earlier papers'
reviews carry only at their actual inherited scope. Claude provided adversarial AI review of the preceding manuscript,
reconstructing the new argument and checking its finite evidence;
the report records the exact reviewed edition and scope. Robert Barritz directed scope and checking
and retains responsibility for release and corrections. No qualified
human mathematical examination or formal verification of the new work
is recorded; AI examination does not demonstrate human understanding.

\paragraph{Tools and computational resources.}
The decisive finite checks use Node.js exact BigInt arithmetic.
Supporting rational checks use exact integer and fraction arithmetic;
the Gaussian comparisons above use proved bounds with explicit error
control. LaTeX produces the article. Mathematical replay needs no
theorem prover, solver, accelerator or external AI service. The report
records software, resource controls and measured local costs at their
actual scope. AI-service inference resources were not measured.

\paragraph{Reproducibility and supporting material.}
The companion archive is identified as
\file{six_exceptional_support_r2.zip}, Version 1 (internal preparation
R2). Its entry guide is \file{README.md}; \file{REPORT.md} and
\file{assurance.json} distinguish mathematical evidence from package
checks. The entry script \file{verify_package.mjs} separates quick
identity checks, semantic controls, source-coverage reporting and full
replay via \texttt{--quick}, \texttt{--controls}, \texttt{--sources}
and \texttt{--all}. The report records their actual completed scopes;
file presence or identity checking alone is not a proof check.
The support preserves exact sources, outputs, coverage and control
records so that inspection does not require private conversations.

\paragraph{Reuse and declarations.}
Original material is offered under CC0 1.0 Universal. Cited and other
third-party material retains its applicable rights. Inspection of a
source does not itself authorize redistribution of that source.

\paragraph{Corrections.}
Reports may be submitted at
\href{https://tally.so/r/XxVr7O}{\texttt{https://tally.so/r/XxVr7O}},
identifying this edition and the affected statement. Released editions
will be preserved, with substantive corrections linked to the versions
they affect. The supporting Control Sheet records the response process.

\end{document}